\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks,allcolors=blue!48!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finitary isomorphisms of Markov shifts with finite expected coding time},pdfauthor={Xuyang Peng}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\Om}{\Omega}
\newcommand{\M}{\mathcal M}
\newcommand{\Ga}{\mathcal G}
\newcommand{\Ua}{\mathcal U}
\newcommand{\Ma}{\mathcal A}
\newcommand{\Sa}{\mathcal S}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\intt}{int}
\DeclareMathOperator{\diag}{diag}
\title{Finitary isomorphisms of Markov shifts\\with finite expected coding time}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove the Good Finitary Conjecture for finite-state Markov shifts.
For irreducible chains the Perron root function of the entrywise powers
and the subgroup generated by the lengths and log weights of closed walks
classify isomorphism with finite expected coding time in both directions.
Whenever the data agree, both codes can be chosen to have magic words
and exponentially decaying coding tails.
We construct matching prefix codes of return paths. Their existence rests
on coefficientwise positivity of two quotients of path-counting series,
including at weights close to the boundary of the cycle-mean polytope.
We also classify equivariant codes for finite group actions normalized by
the shift and common magic word codes for families of Markov measures.
For real-analytic families on fixed graphs, pointwise existence on a positive-measure
parameter set gives one code on the whole connected domain.
Finally, two irreducible shifts of finite type are Markov equivalent
in Tuncel's sense exactly when their ordered cohomology groups are
isomorphic with order unit.
\end{abstract}
\tableofcontents
\clearpage

\section{Introduction}

A finitary isomorphism of stationary processes reads a finite window of
the sample to produce the symbol at the origin, and allows the same type
of recovery in reverse. The size of the window can depend on the sample.
For irreducible finite-state Markov chains, Keane and Smorodinsky
\cite{KS} proved that entropy and period classify these isomorphisms.
Parry \cite{Parry} asked what happens if the mean window size must be
finite. Even for independent processes the answer changes dramatically.
The probabilities of individual symbols, up to permutation, can then be
recovered from the isomorphism class \cite{Sch84}.

We work throughout with two-sided shifts. Present a finite-state
irreducible stationary Markov chain by its stochastic matrix $P$ on
the graph of its positive entries. Denote its shift by $\sigma$ and its
measure by $\mu_P$. For a path $D$ let $|D|$ count its edges and let
$w_P(D)$ be the product of their transition probabilities. Define
\begin{align}
 \beta_P(t)&=\rho(P^{(t)}),\qquad
 P^{(t)}_{uv}=
 \begin{cases} P_{uv}^t & P_{uv}>0,\\0& P_{uv}=0,\end{cases}
 \quad t\in\R,\label{beta}\\
 L_P&=\left\langle (|D|,\log w_P(D)):D\text{ a closed walk}\right\rangle
 \ \le\ \Z\times\R .\label{loop}
\end{align}
Here $\rho$ denotes spectral radius. We compare actual subgroups, without
taking closures. The length projection of $L_P$ is $a\Z$ where $a$ is
the period.

An isomorphism is an invertible measure-preserving map modulo null sets
commuting with the shift. On invariant conull domains the coding radius
$R(x)$ of a finitary map is the least $r\ge0$ for which $x[-r,r]$ determines
the output at zero. Finite expected radius is equivalent to the existence
of determining windows whose memory and anticipation have integrable
sum. We say a map has a \emph{magic
word} $W$ if for any two disjoint occurrences the input block including
the copies determines the output between them, including the last site of
the first copy. Write $\Om_X$ for the doubly transitive points of $X$,
those seeing every allowed word arbitrarily far in both directions.

\begin{main}\label{mainA}
For two irreducible finite-state Markov shifts the following are equivalent.
\begin{enumerate}
\item Their functions $\beta_P$ and groups $L_P$ agree.
\item They are finitarily isomorphic with finite expected coding radius
in both directions.
\item There is a shift-commuting homeomorphism between their doubly
transitive points carrying one law to the other, with a magic word in
each direction.
\end{enumerate}
The isomorphism in {\rm(3)} has exponential coding tails in both directions.
\end{main}

To compare with the classical formulation, let $\Delta_P$ be the
multiplicative group of ratios of weights of equal-length paths with
common endpoints, and $\Gamma_P$ the group generated by closed-walk
weights. Closing the paths by a common return gives the inclusion from right to left in
\[
 L_P\cap(\{0\}\times\R)=\{0\}\times\log\Delta_P .
\]
For the other, realize a signed combination of closed walks of net length
zero by two copies of a tour visiting their base vertices. In one copy
insert the positive walks and in the other the negative ones, with
multiplicities. Thus $L_P$ records $\Delta_P$, the group $\Gamma_P$
by projection, and the distinguished coset $c^a\Delta_P$ where
$(a,a\log c)\in L_P$. Conversely these data with the period recover $L_P$.

The necessity in Theorem~\ref{mainA} is classical. Krieger \cite{Krieger}
obtained the ratio group, Parry and Schmidt \cite[Theorem~5.5]{PS}
obtained the weight data including the periodic case, and
Schmidt \cite[Theorem~4.1]{Sch84} proved invariance of Tuncel's
$\beta$-function \cite{Tuncel81}. Sufficiency answers the finite-mean
question in \cite{Gomez,Mouat,Serafin}. For mixing shifts it proves
the magic word conjecture of Boyle, Buzzi and G\'omez
\cite[Remark~8.4]{BBG}, formulated as the Good Finitary Conjecture
in \cite[Conjecture~9.1]{Boyle}.
We use the Perron-root convention for $\beta$.
Boyle uses the distinguished characteristic factor. The equivalence
of the two conventions for comparison follows from the argument in
Lemma~\ref{common} below.

\subsection{Earlier constructions}

Marcus and Tuncel \cite[Theorem~5.1 and its proof]{Marcus} showed that
equality of $\beta$ gives equality of the Perron roots in independent
weight variables and of the weight-per-symbol polytopes. They also
proved equality of the $\beta$-functions on corresponding faces.
Their Corollary~5.11 established sufficiency
for primitive chains of ratio-group rank one, even for almost block
isomorphism. Their Example~5.8 separates almost block isomorphism from
finite-mean finitary isomorphism in higher rank. In particular, requiring
a common finite-state extension with degree-one block maps would exclude
some pairs of interest here.

Mouat and Tuncel \cite[Theorem~1.1]{Mouat} constructed finite-mean
isomorphisms under an additional identity for weighted counts of paths of
every length, using two nonnegative polynomial vectors. A suitable
nonnegative row and column of an intertwining matrix suffice for that
identity. Their construction uses weight-preserving bijections and
markers. G\'omez \cite{Gomez} developed a calculus of elementary moves
with power series for magic word isomorphisms. In their study of almost
isomorphism of countable Markov shifts, Boyle, Buzzi and G\'omez
\cite[Lemmas~5.1--5.2]{BBG} group loops by concatenating a loop
from one class with an arbitrary string from another, then iterate to
delete loops of specified lengths. Here we choose the two stopping rules
simultaneously, keeping the entire weight of each stopped path. This
leads to a common series with a coefficientwise positivity problem.

The moment condition matters. Harvey and Peres \cite{HP} gave a
variance obstruction at the half moment. Gabor \cite{Gabor} obtains
all moments below one half for equal-entropy aperiodic finite-state
Markov chains. A separate refinement for Bernoulli shifts by Nicoara
and Popa \cite{NP} preserves the relation of finite substitutions of
equal product. Here one must account also for the change in probability
under substitutions of unequal product.

\subsection{The construction}

For a first view take mixing chains and forget the group action. Label
edges by integer vectors so that length and label determine the weight
of a loop. At a base vertex in each graph let $G_i$ count all loops by
length and label, including the empty loop, and $F_i$ the first returns.
Then $G_i=(1-F_i)^{-1}$. Choose one long first return in each graph as
a marker, with monomial $M_i$. We want two prefix codes of concatenated
first returns, with the same series $C$ of stopped words. Write $U_i$
for the series of prefixes still open. Appending one return gives
\[
 U_i=1+U_iF_i-C.
\]
Every candidate ending with the marker must stop. It is enough to set
$C=U_1M_1+U_2M_2$, so that each side can stop all these candidates and
make up the rest by arbitrary choices. Solving gives
\begin{equation}\label{introU}
 U_i=\frac{G_i}{1+G_1M_1+G_2M_2}.
\end{equation}
The main problem is to prove that both quotients have nonnegative
coefficients. Even the two marker monomials can differ.

Two estimates will establish positivity. First, the multivariate
identity of Marcus and Tuncel gives a common Perron pole. The denominator in
\eqref{introU} cancels this pole and moves it slightly, leaving a positive
leading amplitude. We extract coefficients at a saddle of the
\emph{moved} pole. Second, the markers have mean labels well inside the
cycle-mean polytope. In directions of large tilt their exponential
penalty dominates all polynomial losses in a direct count of paths.
The direct count uses an integer circulation near the tilted equilibrium
flow even when some expected edge counts are arbitrarily small.

The proof treats finite group actions and arbitrary families of transition
laws at the same time. Section~\ref{data} states the joint criterion and
proves necessity. Sections~\ref{labels} and \ref{parse} set up the
construction and deduce the coding results from a matrix positivity lemma.
Sections~\ref{large} and \ref{central} prove the lemma. The remaining
sections treat families, Markov equivalence and finite-window observations.

\section{Symmetries and families of measures}\label{data}

Fix a finite group $G$ and an automorphism $\alpha$ of $G$. Consider
a continuous left action by homeomorphisms on an irreducible shift of
finite type $X$ satisfying
\begin{equation}\label{skew}
 \sigma g=\alpha(g)\sigma \qquad(g\in G).
\end{equation}
All maps comparing two actions intertwine each named element of $G$.
We allow points with stabilizers and actions with a kernel.
Let $(\mu_\lambda)_{\lambda\in I}$ be a nonempty family of fully supported
invariant Markov laws of uniformly bounded memory on $X$, each preserved
by $G$. The index set is arbitrary.

\subsection{Presentations and data}

Use a one-step vertex shift with one-step stochastic matrices $P_\lambda$
on its edges and
\begin{equation}\label{edgeaction}
 (gx)_j=(\alpha^j g)x_j,\qquad
 P_\lambda(gu,(\alpha g)v)=P_\lambda(u,v).
\end{equation}
Here the letters carry a permutation action. To obtain such a presentation
first take higher blocks to make the graph and measures one-step.
As in \cite[\S2]{AKM}, use at time $j$ the tuple
$((h\sigma^j x)_0)_{h\in G}$. Its identity coordinate recovers the
old letter and its indices are permuted by right multiplication.
Local consistency with the identity coordinates gives finite type.
For completeness, take a common radius $r\ge1$ for the tuple functions,
available by compactness. Given the past tuples through time zero, we know
the past original letters. Only the last $r$ tuples impose further
constraints on the future original letters. Those constraints and the
tuple at time one use the original past only back to time $-2r$.
The Markov property therefore gives a common finite memory bound.
A final higher block presentation gives \eqref{edgeaction}, the probability
identity following from invariance of the one- and two-letter probabilities.
All these changes of presentation have bounded windows in both directions.
They preserve the existence of finite-mean codes by a bound using a fixed
finite sum of translated radii. A magic word can be transported by
taking a cylinder certifying its occurrence with fixed collars at both ends.

Write $\ell(e)=(\log P_\lambda(e))_{\lambda\in I}$ on the edges, and
$\ell(D)$ for its sum along a path. Put
\[
 E=\Z\times\R^I,\qquad d(D)=(|D|,\ell(D)),\qquad
 L=\langle d(D):D\text{ closed}\rangle\le E.
\]
For finitely supported $t\in\R^{(I)}$ let
\[
 B(t)=\log\rho\big((\exp\langle t,\ell(u,v)\rangle)_{uv}\big)
\]
with zero entries off the graph. In particular $B(0)$ is topological
entropy. Let $a$ be the positive generator of the length projection of
$L$. Number the cyclic components $X_j$, $j\in\Z/a\Z$, so that
$\sigma X_j=X_{j+1}$. A vertex has phase $j$ if its cylinder at zero
lies in $X_j$. Each $g$ permutes these components, since it commutes
with $\sigma^{a\ord(\alpha)}$, which is mixing on each component.

For each phase record
\begin{equation}\label{table}
 N_j=\{g\in G:g|_{X_j}=\mathrm{id}\},\qquad
 \tau_j(g)=d(D)+L\in E/L \quad(D:b\longrightarrow gb,\ b\text{ of phase }j).
\end{equation}
Two paths with the same endpoints have equal data modulo $L$, by appending
a common return. To change $b$ to another vertex $b'$ of phase $j$, take
a path $H$ from $b$ to $b'$ of length divisible by $\ord(\alpha)$,
using mixing of $\sigma^a$ on the phase. Its transform under $g$
goes from $gb$ to $gb'$ with the same data. Comparing the two routes
from $b$ to $gb'$ proves independence of the base. The same comparison
along one edge gives $\tau_{j+1}(\alpha g)=\tau_j(g)$.
The length in $\tau_j(g)$ modulo $a$ records the change of phase.
For $\alpha=\mathrm{id}$ we get the global kernel and a single
homomorphism $G\to E/L$, by concatenation.

\begin{main}\label{mainB}
Two such families admit a single shift- and $G$-equivariant homeomorphism
of the doubly transitive sets carrying each law to its partner, with a
magic word in each direction, if and only if $B,L$ and the tables
\eqref{table} agree, allowing a common cyclic offset when matching phases.
The coding tails are exponential, uniformly on any subfamily with a
common positive lower bound for the allowed transition probabilities on
both sides.

For a single pair of laws this is also equivalent to the existence of a
shift- and $G$-equivariant isomorphism with finite expected radii in
both directions.
\end{main}

For trivial $G$ and a single pair this gives Theorem~\ref{mainA}.
The action in \eqref{skew} was studied up to almost topological conjugacy
by Adler, Kitchens and Marcus \cite{AKM}. Dykstra \cite{Dykstra} treated
right closing almost conjugacy for commuting actions and regular
isomorphism with maximal-entropy laws. For a maximal-entropy law a path
from $b$ to $gb$ has weight $\exp(-|D|B(0))$, as follows by normalizing
the adjacency matrix by its Perron vector and using the symmetry of that
vector proved below. The next example exhibits the additional obstruction
for general laws.

\begin{example}\label{flips}
On $(\Z/2\Z)^2$ take independent flips of the two coordinates with
probabilities $1/3,1/4$ at each step. Compare the two commuting
actions of the group of order two by translation in the first or
the second coordinate. A path of length $n$ with flip counts $i,j$ has
weight $2^{-n}2^{-i}3^{-j}$. A loop requires both counts even, and
two-step double flips compared with stays give $\Delta=\langle4,9\rangle$.
After removal of the factor $2^{-n}$ the two translations give classes
of $1/2$ and $1/3$ modulo $\Delta$, respectively. Thus the actions are
free on the same mixing chain and cannot be interchanged by a finite-mean
isomorphism.
\end{example}

\subsection{Necessity by inserting a path}\label{insertion}

We give a direct argument to retain all coordinates of the weight and
keep track of the group element. The use of nonsingular changes of a
finite block goes back to the invariance arguments of
\cite{Krieger,PS,Sch84,Sch86,Sch87}.

In the single-law case use invariant conull domains on which the maps
are mutually inverse and intertwine the actions. In the family case
use $\Om_X,\Om_Y$. These sets are $G$-invariant even for \eqref{skew}.
Indeed, let $q=a\ord(\alpha)$ and $x\in\Om_X\cap X_j$. The forward
limit set under $\sigma^q$, together with its $\sigma^{ia}$-translates
for $0\le i<q/a$, covers $X_j$. One of these closed invariant sets has
interior, hence is all of $X_j$ by transitivity. The same holds backwards.
Now $g$ commutes with $\sigma^q$ and carries components onto components.

Taking ergodic components of a power divisible by both periods shows
that the periods agree and the phase match is a rotation. In the family
case the match holds everywhere on the domains by relative continuity
and full support of any one law. The subgroups $N_j$ agree by
equivariance and continuity of the actions on each full support.

We use a property of a map $\Phi$ on an invariant conull domain.
For each $x$ there is a finite $m=m(x)$ such that for \emph{all} $x'$
in the domain
\begin{equation}\label{cut}
\begin{aligned}
 x'_{(-\infty,0]}=x_{(-\infty,0]} &\ \Longrightarrow\
 (\Phi x')_{(-\infty,-m]}=(\Phi x)_{(-\infty,-m]},\\
 x'_{[0,\infty)}=x_{[0,\infty)} &\ \Longrightarrow\
 (\Phi x')_{[m,\infty)}=(\Phi x)_{[m,\infty)}.
\end{aligned}
\end{equation}
Finite expected radius implies \eqref{cut} after a conull restriction,
since $\sum_{j\in\Z}\Pr(R>|j|)<\infty$ implies $R(\sigma^j x)\le|j|$
for all sufficiently large $|j|$. See also \cite[Proposition~4.4]{Sch86}.
A magic word implies \eqref{cut} at every doubly transitive point by
using copies in each half-line. The domain in the single-law case
can always be intersected over the group generated by $G$ and the shift.

Fix a vertex $b$ of phase $j$ and a path $D:b\to gb$ of length $n$.
For $x_0=b$ let $Jx$ agree with $x$ up to time zero, traverse $D$
from $0$ to $n$, and have $(Jx)_{n+k}=(gx)_k$ for $k\ge0$.
It is a partial bijection. Direct computation on cylinders gives
\begin{equation}\label{mult}
 \mu_\lambda(JA)=\exp(\ell_\lambda(D))\,\mu_\lambda(A)
\end{equation}
for all measurable $A$ in its domain, using \eqref{edgeaction} for the
right tail. In particular the required conull restrictions hold
simultaneously for $x,Jx,gx$ almost everywhere. In the family case the
insertion preserves double transitivity.

Put $y=\Phi x$, $y'=\Phi Jx$. By \eqref{cut} at $x$ and $gx$ there are
$s<0<r$, with $r$ divisible by $q$, such that
\[
 y'_k=y_k\quad(k\le s),\qquad
 y'_{n+k}=(\alpha^k g)y_k\quad(k\ge r).
\]
Cover the domain by the countably many measurable pieces with fixed
$s,r$ satisfying these agreements and fixed paths $A=y[s,r]$ and
$A'=y'[s,n+r]$. On each piece $\Phi J\Phi^{-1}$ replaces $A$
by $A'$ and transforms the tail starting at $r$ by $\alpha^r g=g$.
The output analogue of \eqref{mult} has multiplier
$\exp(\ell_\lambda(A')-\ell_\lambda(A))$. Comparing the measures of a
piece and its image gives, on each positive-measure piece,
\begin{equation}\label{insert}
 d(A')-d(A)=d(D).
\end{equation}
For the family assertion we need the same piece for every $\lambda$.
At any doubly transitive $x$ fix a magic copy in the unchanged past and
another in the future of $gx$. Choose $s,r$ beyond these copies.
The outside equalities then hold for all continuations in the domain
with these copies fixed, by pairing them with further copies towards
infinity. Fix the two output paths by continuity. This leaves a relative
cylinder of positive measure for every law, proving \eqref{insert}
simultaneously.

For $g=1$ the left side of \eqref{insert} belongs to the target loop
group by common endpoints. Applying the same proof to the inverse
identifies the two groups $L$. For general $g$, $A'$ ends at $g y_r$
and $y_r$ has the matched phase $j$. Append any path from $y_r$ to
$g y_r$ to $A$ and compare with $A'$. This proves equality of the tables.

For pressure insert all loops $D$ at $b$ into a single $x$. In the
single-law case choose $x$ outside the null exceptions for all these
countably many insertions and all null pieces above. With $g=1$ we can
fix $s,r$ from \eqref{cut} at $x$, independently of length and filling.
In the family case use the same two fixed magic copies for all insertions.
For fixed $n$, the output paths $A'_D$ are distinct by injectivity since
the outside is common. Hence
\[
 e^{\langle t,\ell(A)\rangle}
 \sum_{D:b\to b,\,|D|=n}e^{\langle t,\ell(D)\rangle}
 \ \le\ \sum_{|H|=n+r-s} e^{\langle t,\ell(H)\rangle},
\]
where $A,H$ are in the target. Logarithmic growth along multiples of $a$
gives $B_X(t)\le B_Y(t)$ by Perron--Frobenius. Reversal gives equality.
This also proves invariance of all the data under the bounded recodings
used in this paper.

\section{Labels, pressure and markers}\label{labels}

Suppose from now on that the data in Theorem~\ref{mainB} agree, with
the phases aligned. If one graph is a directed cycle, both are, since
a strongly connected graph with branching has positive topological
entropy. Indeed two different paths returning to a branching vertex
with different initial edges give two different loops of the same length
by repetition. For cycles the phase match gives the desired map,
including equivariance by the length part of \eqref{table}.
We henceforth assume positive topological entropy.

\subsection{A common lattice}

Since simple cycles generate the loop group, its length kernel is
finitely generated and torsion free. Write
\[
 L=\Z(a,ac)\oplus\bigoplus_{\nu=1}^d\Z(0,q_\nu),
 \qquad c,q_\nu\in\R^I,\qquad Qk=\sum_{\nu=1}^d q_\nu k_\nu .
\]
Here $c$ is in logarithmic coordinates. The linear map $Q$ is injective
on $\Q^d$. Put $b_G=|G|$.
There are vertex potentials $s_u\in\R^I$ and labels
$k_e\in b_G^{-1}\Z^d$ on each graph with
\begin{equation}\label{labels0}
 \ell(e)=c+Qk_e+s_v-s_u,\qquad
 k_{(gu,(\alpha g)v)}=k_e,\qquad s_{gu}=s_u
 \quad(e:u\to v).
\end{equation}
First let $s_v$ be the sum of $\ell-c$ along a fixed path from a root
to $v$. Comparing two paths to $v$ by appending a common return shows
that the first identity holds with integral labels. Now average that
identity over the edge action in \eqref{edgeaction}. The two vertex
terms average over the same group since $\alpha$ is bijective.
Every closed walk retains its label sum by injectivity on rational
vectors. Write $k(D)=\sum_{e\in D}k_e$.

The image of the signed integral circulations under total length and
label is exactly $a\Z\times\Z^d$. Indeed closed walks generate the
circulation lattice, since one may add a large multiple of a strictly
positive integral circulation, decompose into cycles and then subtract
that multiple. The assertion follows from the description of $L$.
In particular, at any chosen vertex there are pairs of equal-length
loops with label differences the coordinate vectors of $\Z^d$, by
the tour construction in the introduction.

We give the version of the multivariate argument of
\cite[pp.~159--160]{Marcus} for a family of weights. For a single
law the use of the ratio-group basis here also follows
\cite[p.~363]{Mouat}. A finite linear
combination of evaluations supplies a single separating direction.
We use a resultant to identify the common branch in the presence of
fractional labels.

\begin{lemma}\label{common}
On graph $i$ form $A_i(x)$ with entries $x^{k_e}$ on edges and zero
elsewhere. Here $x^k=\prod_\nu x_\nu^{k_\nu}$. For $\theta\in\R^d$ the
functions $p_i(\theta)=\log\rho(A_i(e^\theta))$ coincide.
\end{lemma}
\begin{proof}
The functions are real analytic by simplicity of the positive Perron
eigenvalue. For $\theta_\nu=\langle t,q_\nu\rangle$, diagonal similarity
in \eqref{labels0} gives $p_i(\theta)=B(t)-\langle t,c\rangle$.
Choose one finitely supported $t$ for which the coordinates of $\theta$
are rationally independent. Indeed a finite set of evaluations separates
the finite-dimensional real span of the $q_\nu$. Within the linear
combinations of these evaluations avoid the countably many proper
hyperplanes given by nonzero integer combinations of the $q_\nu$.
The two Perron roots agree on the line through this $\theta$.

Work over the field of rational functions in $x_\nu^{1/b_G}$.
Divide the two monic characteristic polynomials by their monic gcd.
The residual factors have nonzero resultant. On our line every nonzero
Laurent polynomial restricts to a nontrivial sum of exponentials with
distinct real exponents. Thus at some point on the line we can specialize
the factorizations avoiding all denominators and the zeros of the
resultant. The common root is then a root of the gcd, simple in both
polynomials. The two branches agree on a neighborhood by the implicit
function theorem applied to the gcd. Analytic continuation gives the
claim. For $d=0$ equality at the only point suffices.
\end{proof}

For the single-law comparison with \cite[\S9]{Boyle}, the same argument
can be made directly in the eigenvalue variable for $P^{(t)}$.
Include all exponentials in both characteristic polynomials and their
given factorizations in one finitely generated multiplicative group of
exponentials. Its real group ring is a Laurent polynomial ring.
The common monic gcd lies in the ring by Gauss's lemma and carries the
Perron branch by the preceding argument, hence also at $t=1$. Simplicity
at $1$ singles out the same monic irreducible factor there on both sides.
This argument works in any common enlargement containing the factors
being compared. Conversely a shared distinguished factor gives the same
simple branch near $1$ and hence the same $\beta$.

\subsection{Cycle means}

Write $p$ for the common function. On each graph take the convex hull $K_i$
of the mean labels $k(D)/|D|$ of simple cycles. By cycle decomposition this
is the set of labels of nonnegative real circulations of total mass one.
It has full dimension by the pairs of loops above. Its support function is
\begin{equation}\label{support}
 h_{K_i}(\theta)=\lim_{t\to+\infty}p(t\theta)/t .
\end{equation}
Repeating a maximizing cycle gives the lower bound. Removing cycles from
an arbitrary path of length $n$ leaves a bounded-length path, so that its
scalar label is at most $nh_{K_i}(\theta)+O_\theta(1)$. The number of
paths is at most exponential in $n$ independently of $t$. Taking $n$-th
roots and then letting $t$ grow proves the upper bound.
Thus $K_1=K_2=K$.

For real $\theta$ let $r$ be a positive right Perron vector on the graph
under consideration. Define the tilted stochastic probabilities and their
stationary distribution by
\[
 P_{\theta,e}=e^{\theta\cdot k_e-p(\theta)}r_v/r_u
 \quad(e:u\to v),\qquad \pi_\theta P_\theta=\pi_\theta .
\]
The right and left Perron vectors are constant on letter orbits.
Indeed $A_i(e^\theta)(r\circ\alpha(g))=e^{p(\theta)}(r\circ g)$.
Summing over $g$ gives an invariant positive right eigenvector and
simplicity applies. The transposed identity gives the left vector.
In particular $\pi_\theta$ is constant on these orbits.
Differentiating the Perron eigenvalue with left vector
$(\pi_\theta(u)/r_u)_u$ yields
\begin{equation}\label{grad}
 \nabla p(\theta)=\sum_{e:u\to v}\pi_\theta(u)P_{\theta,e} k_e .
\end{equation}
For $w\in\intt K$, $p(\theta)-\theta\cdot w$ tends to infinity with
$|\theta|$, by a ball about $w$ in $K$ and the bound $p(\theta)\ge h_K(\theta)$ from repeating cycles.
Thus some $\theta$ satisfies $\nabla p(\theta)=w$. Moreover
\begin{equation}\label{gap}
 p(\theta)>h_K(\theta).
\end{equation}
Every simple cycle contains a vertex with another outgoing edge, so
the product of tilted probabilities around it is strictly below one.

A positive-length path between vertices in a common letter orbit has
mean in $K$. Sum the edge counts of its transforms over $G$. Initial
and terminal vertices each run uniformly over that orbit, so the sum
is a circulation. All transforms have identical label. Also the Perron
factors cancel on such paths. Both facts will be used in counting paths
near the boundary of $K$.

\subsection{A base orbit and forced returns}\label{markers}

In each graph choose a closed walk traversing every edge. Its mean is
interior to $K$. Indeed, from its strictly positive normalized circulation
we can subtract a small multiple of any cycle flow. A supporting functional
maximized at its mean would have to be maximized on all of $K$.

Pass to a fixed higher block graph using forward blocks as vertices
and inheriting labels and probabilities from the appended edge.
Choose in each graph a vertex $b_i$ of phase zero satisfying
\begin{enumerate}
\item its stabilizer is $N_0$,
\item its orbit misses the lift of the chosen periodic walk.
\end{enumerate}
To see this, each $g\notin N_0$ has fixed set in $X_0$ closed with
empty interior, since it is proper and invariant under
$\sigma^{a\ord(\alpha)}$. Take a cylinder avoiding their finite union
and translate by a multiple of $a\ord(\alpha)$ so it uses nonnegative
coordinates only. Extend a defining block to the right. The number of
extensions is unbounded, whereas the periodic walk and its finitely
many transforms have bounded block complexity. This gives both
properties. Closed walks lift periodically with unchanged length and
label and project with the same data. The Perron vector lifts by the
last letter and \eqref{labels0} still holds with the potential at that
letter. In the symmetry identity the acting element at the appended edge
is a fixed power of $\alpha$ applied to $g$, which still ranges over $G$.
The loop pairs and lattice properties therefore persist.

Index the orbit of $b_i$ by the common transitive left $G$-set
$D=G/N_0$ of cardinality $h$. Write $b_{i,u}$ for its vertices.
The phase $j_u$ of $b_{i,u}$ is independent of $i$ by \eqref{table}.
For $u=gN_0$ put $\gamma_u=\tau_0(g)$. This is well-defined by the
choice of stabilizer. For any path from $b_{i,u}$ to $b_{i,v}$ its data
modulo $L$ are
\begin{equation}\label{coset}
 (n,nc+Qk)+L=\gamma_v-\gamma_u
\end{equation}
where $n,k$ are its length and label. Indeed prepend a path from $b_i$
to $b_{i,u}$ and use \eqref{labels0}. By rational injectivity the
length and label in \eqref{coset} are fixed modulo
$a\Z\times\Z^d$. These constraints are identical on the two sides and
add under concatenation even if successive factors come from different
graphs.

Go from the orbit to a vertex of the lifted walk, repeat the walk many
times, and return to the orbit. Trim the connecting paths at the last
orbit visit before the repetitions and the first one afterwards.
The resulting path is a single first return to the orbit. Take its
transforms as markers. There is one marker per initial orbit vertex,
since each such stabilizer fixes every sequence in the corresponding
phase (conjugate the assertion for $b_i$). The map of starting vertices
to terminal vertices is surjective by \eqref{edgeaction} and hence a
permutation. The marker matrix is consequently
\begin{equation}\label{markerM}
 M_i=z^{L_i}x^{a_i}D_i
\end{equation}
with $D_i$ a permutation matrix. The presentations and the walk have
been fixed before choosing the repetition counts. For all sufficiently
late choices the means $a_i/L_i$ lie in a fixed compact subset of
$\intt K$. By \eqref{gap} on compact sets of tilts and the interior
ball bound for large tilts, there is a constant $\kappa>0$ such that
\begin{equation}\label{penalty}
 L_i p(\theta)-\theta\cdot a_i\ge\kappa L_i(1+|\theta|)\qquad(\theta\in\R^d).
\end{equation}
We shall take $m=\min(L_1,L_2)$ sufficiently large. The notation also
covers $d=0$, with a single label and a single tilt.

\section{Simultaneous stopping and the isomorphism}\label{parse}

Use matrices indexed by $D$ over formal series in $z$ with Laurent
polynomial coefficients in the $x_\nu^{1/b_G}$. Products record successive
paths, the first factor traversed first. Let $F_i$ count nonempty
first returns to the orbit with monomials $z^n x^k$. Let $G_i$ count all
paths between orbit vertices, including the empty ones. With $\mathrm{Id}$
denoted by $1$ in matrix formulas,
\[
 G_i=[(1-zA_i(x))^{-1}]_{D,D}=(1-F_i)^{-1}.
\]
Set
\begin{align}
 S&=G_1M_1+G_2M_2,\qquad U_i=(1+S)^{-1}G_i,\label{mat}\\
 C&=U_1M_1+U_2M_2 .\nonumber
\end{align}
Since $1-C=(1+S)^{-1}$, we have
\begin{equation}\label{rec}
 U_i=1+U_iF_i-C .
\end{equation}
The order in \eqref{mat} makes this a recursion by appending at the
right end. The matrices need not commute.

\begin{lemma}[Positivity]\label{pos}
For all sufficiently large $m$, every coefficient of every entry of
both $U_i$ is a nonnegative integer.
\end{lemma}

We first prove the coding assertions assuming Lemma~\ref{pos}. This
will explain why it suffices to establish positivity even when the
two graphs have very different numbers of loops near extremal weights.

\subsection{Building two codes}

Keep the empty prefix open at every orbit vertex. At length $n>0$ the
candidates are extensions of previously open prefixes by a single first
return to the orbit. Sort by label and the two endpoint indices.
In each class stop exactly the number prescribed by $C$, with the
compulsory rule that every candidate ending in a marker must stop.
Keep all remaining candidates open. The first-return decomposition is
unique. Inductively the candidate counts are the corresponding coefficients
of $U_iF_i$, using only open prefixes of length less than $n$. The compulsory
counts are the coefficients of $U_iM_i$, at most the prescribed counts.
Equation~\eqref{rec} and Lemma~\ref{pos} ensure that enough candidates
are available and leave open counts $U_i$. Stopped words are never extended.

For length $n$ the action transforms the endpoint pair $(u,v)$ into
$(gu,(\alpha^ng)v)$. Every matrix coefficient respects this action
since the property passes through sums and products, with the second
path transformed by the element at the concatenation time.
Make stopping choices at one representative per orbit of classes and
translate them. An element stabilizing the initial vertex fixes every
path starting there, by the choice of base, so this is consistent.
The two sets of stopped words now have identical counts in each class.
Match them by bijections using the same representative rule. Corresponding
paths have the same transition-product probabilities for \emph{all}
$\lambda$ by \eqref{labels0}, since the potential cancels between orbit
vertices.

\subsection{Parsing on the line}

At a visit to the orbit, start a word, read successive first returns
until it stops, then start again. Every subsequent complete marker
forces a cut at its end. Indeed no cut can split a first return, and
there is a compulsory stop when this return is appended. For a doubly
transitive input, start at the end of an earlier marker. The parsing
after the end of any later marker is independent of how early one started.
This defines the cuts and words on the whole line. In particular the
event of a cut at time zero is measurable from the past through zero.
Replace the stopped words with their partners, keeping the endpoints
at the same times. Endpoint indices agree at every join. The rule
commutes with shift and with the given actions, since the group element
acting at a cut at time $j$ is $\alpha^j g$. Two copies of a particular
marker determine the output from the end of the first through the end
of the second. These assertions hold for either replacement rule.

\subsection{Stationarity and the inverse}

Fix a parameter and suppress it. Let $B_i$ be the event of a cut at
zero and $\nu_i=\mu_i(\cdot\mid B_i)$. The event is of positive
probability by the marker rule. It is $G$-invariant, so the initial
vertex under $\nu_i$ is uniform on $D$. Given the past through a cut,
each stopped word from the current vertex has its transition-product probability. Indeed
the cut is past measurable, and a cylinder specifying a stopped word
already specifies the stop by the prefix rule. A stop occurs almost
surely by marker recurrence. Applying the Markov property at each such
stop determines the entire forward law of the words from the initial
distribution. The induced map to the next cut preserves $\nu_i$,
as one sees by partitioning the target by its preceding gap and shifting
each piece back. Consequently the forward law determines the bilateral
word law. The bijections therefore match the two bilateral laws at cuts.

If $\tau_i$ is the next word length at a cut, partitioning by the last
cut at or before zero gives, for each event $A$,
\begin{equation}\label{tower}
 \mu_i(A)=\mu_i(B_i)\int_{B_i}
       \sum_{j=0}^{\tau_i-1}\one_A(\sigma^jx)\,d\nu_i(x).
\end{equation}
The prefactor is the reciprocal of the mean word length at a cut.
Word replacement preserves lengths, hence both the prefactor and the
offset in \eqref{tower}. The matched bilateral word array with this
offset has exactly the law of the parsed target. Concatenation recovers
a path from the array and offset. Thus the output has the required law
and its own parsing recovers the matched array almost surely. Inverse
replacement recovers the input almost surely.

Both replacements are continuous on the doubly transitive inputs, by
the marker rule. Every target cylinder of positive measure is therefore
forced on some relative input cylinder. Every doubly transitive input
sees that cylinder unboundedly in both directions, so the output is also
doubly transitive. The compositions are continuous there and equal the
identity on dense subsets, hence everywhere there.

Finally, from every starting vertex a fixed allowed word can be reached
and completed within a fixed number of steps with probability bounded
below by a positive constant. Iteration gives exponential waiting tails.
Use this also backwards for the previous occurrence. The two waits plus
a fixed collar bound the coding radius. A common lower bound on allowed
transitions gives a common lower bound on stationary masses by bounded
connecting paths from a state of maximal mass. This controls reversed
transitions too, as well as all probabilities required after fixed
recodings. The bounds are therefore uniform as claimed.

\section{Path counts and positivity at large tilts}\label{large}

Expand $U_i=\sum_{j\ge0}(-S)^jG_i$. Integrality is automatic.
Fix an entry $(u,v)$ and coefficient $(n,k)$ in the support of some
$S^jG_i$, $j\ge1$. All other coefficients equal those of $G_i$.
We have $n\ge m$, and $w=k/n$ is interior to $K$ since a marker occurs
and all other nonempty factors have mean in $K$. Choose $\theta$
with $\nabla p(\theta)=w$. By \eqref{coset}, the congruences on length
and label for a path from $u$ to $v$ hold even if the marker occurs
in the other graph.

\subsection{A lower bound valid close to every face}

Write $g_i(n,k;u,v)=[z^nx^k](G_i)_{uv}$.
We claim there is a constant $D_0$ depending only on the fixed
presentations and the compact set of marker means such that
\begin{equation}\label{lower}
 g_i(n,k;u,v)\ \ge\
 (n+1)^{-D_0}\exp(np(\theta)-\theta\cdot k)
\end{equation}
for all the indicated coefficients when $m$ is large.
The issue is that some expected edge counts under the tilt may be
much smaller than one. We first construct a connected integral
realization within bounded distance of the expected counts.

\begin{lemma}\label{round}
On graph $i$ put $f_e=n\pi_\theta(b)P_{\theta,e}$ for an edge
$e:b\to b'$. There are positive integer edge counts $t_e$ of length
$n$, label $k$ and imbalance from $b_{i,u}$ to $b_{i,v}$, with
$\|t-f\|_\infty$ bounded independently of $n,k,\theta$ and the repetition
counts.
\end{lemma}
\begin{proof}
Let $H$ be the rational matrix mapping edge counts to vertex imbalances
(outgoing minus incoming), length and label. The prescribed affine fiber
contains a signed integral point. Take any connecting path between the
two vertices and correct its length and label by a signed integral
circulation, using \eqref{coset} and the lattice assertion in
Section~\ref{labels}. The integral kernel of $H$ spans its real kernel,
by rational elimination. Choose integral vectors forming a real basis
of the kernel and round coefficients relative to a signed integral
point. This gives a uniform covering radius $R$ in sup norm for integral
points in any such fiber.

By \eqref{grad}, $f$ is a circulation of length $n$ and label $k$.
There is also a circulation $y$ with those data and every coordinate
at least $\epsilon m$ for some fixed $\epsilon>0$. To construct it,
take a strictly positive unit circulation on graph $i$ of mean $w_0$.
Every marker mean $w'$ in the fixed compact set can be written
$\delta_0 w_0+(1-\delta_0)w''$ with $w''\in K$ and a fixed small
$\delta_0>0$. Use this convex combination of unit flows for one marker.
For all remaining factors realize their means by nonnegative unit
circulations on graph $i$. Scale by the respective lengths and add.
To put $f,y$ in the desired fiber add the same bounded signed vector
to both, the counts of a fixed connecting path minus their group
average. This difference has the prescribed imbalance and zero length
and label. Denote the results by $f',y'$, so $f'_e\ge-C_0$ for a fixed
$C_0$, and $y'_e\ge R+2$ for large $m$.

We need a point with room for rounding close to $f'$. In each closed
coordinate orthant, the intersection of $\ker H$ with the orthant
is generated by a finite list of vectors. Use the vertices of its
polytope of unit $\ell^1$ norm, omitting empty sections. Take $\nu>0$
a lower bound on absolute values of all nonzero coordinates in these
lists. If $y'=f'$ we can round at once. Otherwise write $y'-f'$ as a
nonnegative linear combination in its orthant and truncate each
coefficient at $(R+2+C_0)/\nu$. Add the truncated combination to $f'$.
A decrease is no larger than the original decrease. In an increasing
coordinate, either the full increase is retained or some truncated
summand alone contributes at least $R+2+C_0$. Thus every coordinate
is at least $R+2$ and the distance from $f'$ is bounded. Round in
the fiber as above.
\end{proof}

For a vertex $b$ write $t_b$ for the total outgoing count and similarly
$f_b$. Order the multiset of outgoing edges at each vertex. At every
vertex other than the terminal one prescribe as last exit an edge of a
fixed directed spanning tree towards the terminal vertex. At least a
fraction $1/n$ of orders at each such vertex qualify. Start at the
initial vertex and follow the lists. Balance forces termination at the
terminal vertex. Any unused edges are then balanced, and following
unused last exits from a vertex with unused edges forces an unused exit
at the terminal vertex, a contradiction. The path determines its lists,
so there are at least
\[
 n^{-|V_i|}\frac{\prod_b t_b!}{\prod_e t_e!}
\]
paths, with $V_i$ the vertex set. Stirling's estimate and
Lemma~\ref{round} bound the logarithm below by
\[
 \sum_b f_b\log f_b-\sum_e f_e\log f_e-O(\log(n+1))
 =-\sum_e f_e\log P_{\theta,e}-O(\log(n+1)).
\]
Changing the argument of $x\log x$ by a bounded amount costs
$O(\log(n+1))$ even at small counts, by boundedness on a fixed initial
interval. The vertex terms from the Perron vector cancel against the
circulation $f$, giving \eqref{lower}.

\subsection{The cost of inserting a marker}

At $x=e^\theta$ each entry of $[z^\ell]G_i$ is at most $e^{\ell p(\theta)}$,
since after division by that number it is a transition probability.
For a product with $j$ markers there are at most $2^j$ choices of marker
types, $h^j$ choices of intermediate indices since each marker is a
permutation, and $(n+1)^j$ choices of the other $j+1$ lengths with
fixed sum. Evaluating at the positive tilt bounds a single label
coefficient after multiplication by $e^{-\theta\cdot k}$. Thus the
total absolute cost of all nonconstant terms in the geometric expansion,
divided by $\exp(np(\theta)-\theta\cdot k)$, is at most
\begin{equation}\label{seriesbound}
 \sum_{j\ge1}\left(2h(n+1)e^{-\kappa m(1+|\theta|)}\right)^j .
\end{equation}
For every fixed $\delta>0$, if $|\theta|>\delta\log n$ and $m$ is
sufficiently large, this is less than $(n+1)^{-D_0}$ for all $n\ge m$.
This proves positivity in that region. We next choose $\delta$ small
enough to handle all remaining coefficients.

\section{Positivity up to logarithmic tilt}\label{central}

In this section $s\in\R^d$ is a real center and $T=1+|s|$.
Constants denoted by $C$ can increase at each occurrence. The bounds
$e^{CT}$ and radii $e^{-CT}$ use constants independent of the repetition
counts, $s$ and $n$. We will make finitely many reductions of radii on
this scale. This convention allows Cauchy estimates for any fixed
number of derivatives, with a change of $C$.

Use the normalized variables
\[
 \Ga_i(z,\xi)=G_i(ze^{-p(s)},e^{s+\xi}),\qquad
 \Ua_i(z,\xi)=U_i(ze^{-p(s)},e^{s+\xi}),\qquad \xi\in\C^d ,
\]
and likewise $\Ma_i,\Sa$ for $M_i,S$. Evaluation in the fractional
powers of $x$ means using the specified logarithm $s+\xi$. Write
$Q_i(\xi)$ for the matrix with entries $P_{s,e}\exp(\xi\cdot k_e)$
on edges of graph $i$. Cancellation of the Perron factors gives
\begin{equation}\label{normG}
 \Ga_i(z,\xi)=[(1-zQ_i(\xi))^{-1}]_{D,D}.
\end{equation}

\subsection{Gaps for the original matrices}

Every allowed $P_{s,e}$ and stationary mass is at least $e^{-CT}$.
Indeed $|p(s)|\le CT$ by bounded labels and degree. The Perron equation
along bounded paths in both directions bounds ratios of the right
vector by $e^{CT}$, which gives the transition bound. For the stationary
bound use paths from a vertex of maximal mass.
At $\xi=0$ the eigenvalues other than the simple $a$-th roots of unity
have modulus at most $1-e^{-CT}$. A fixed multiple of $a$ makes the
power strictly positive on each phase, with entries there at least
$e^{-CT}$. Subtracting the common part of the rows contracts the diameter
of the coordinates of a complex vector on that phase by a factor at most
$1-e^{-CT}$. Apply this to the phase blocks and take a fixed root.

For $d>0$ there is a fixed $N$ such that for $y\in[-\pi,\pi]^d$
\begin{equation}\label{twist}
 \|Q_i(\ii y)^N\|_\infty\le 1-e^{-CT}|y|^2
\end{equation}
in maximum absolute row-sum norm. From each initial state use a fixed
path to a base, then a pair of equal-length loops differing in the
coordinate of largest $|y_j|$, and pad identically to length $N$.
There are only finitely many choices. The two paths have probabilities
$b,b'\ge e^{-CT}$ and end together. The loss from these two terms of
the row is at least
\[
 b+b'-|b+b'e^{\ii y_j}|
 \ \ge\ \frac{bb'}{b+b'}(1-\cos y_j)
 \ \ge\ e^{-C'T}|y|^2 .
\]
This also explains why no extra Fourier neighborhoods are needed for
the rational edge labels.

\subsection{A scalar pole on a space of matrices}

Let $E_0$ be the $h\times h$ matrix with every entry $1/h$.
The degree-by-degree covariance of the path counts gives constant
row sums and constant column sums, since both actions on $D$ are
transitive. The two sums agree by summing all entries. Thus $\Ga_i$
and $\Ma_i$ commute with $E_0$ and split on its range and kernel.
This splitting will be used at the positive pole. At the other poles
we will transport the result by a diagonal conjugation.

We detail the analytic estimates at the original pole. Take
$\eta=e^{-C_1 T}$ sufficiently small that the disks of radius $3\eta$
about the $a$-th roots of unity are disjoint, and all other eigenvalues
at zero twist have modulus at most $1-10\eta$. For
$|z|\le1+2\eta$ outside the disks $|z-\omega|<\eta/3$, $\omega^a=1$,
the modulus of $\det(1-zQ_i(0))$ is at least $e^{-CT}$ by its fixed
number of factors. For $|\xi|\le r_0=e^{-C_2 T}$ with $C_2$ large
the determinant changes there by less than half this bound, by bounded
first derivatives of the entries. The adjugate formula gives the bound
$e^{CT}$ for the inverse there. Rouch\'e's theorem on each inner circle
gives one zero inside, simple. Near $1$ this zero is $1/\lambda_s(\xi)$,
where
\[
 \lambda_s(\xi)=\exp(p(s+\xi)-p(s))
\]
uses the analytic germ of the Perron root. This germ is common by
Lemma~\ref{common} and uniqueness of analytic continuation from real
variables.

In $|z-1|\le 2\eta$ the only singular part of \eqref{normG} is on the
range of $E_0$. Indeed for real $\xi$ the Perron projection restricted
to the orbit has all entries identical by invariance of both Perron
vectors and of the normalizing diagonal there. This equality continues
to complex $\xi$. Thus on $\ker E_0$ the restriction of $\Ga_i$ is
holomorphic, and on $\operatorname{ran}E_0$ it acts by the row sum
\begin{equation}\label{num}
 \frac{N_i(z,\xi)}{1-z\lambda_s(\xi)},\qquad
 N_i(1,0)=h\pi_{i,s}(b_i).
\end{equation}
Here $\pi_{i,s}$ denotes the stationary probability in graph $i$ at
tilt $s$. The numerator is holomorphic. Both the numerator and the
restriction to $\ker E_0$ are bounded by $e^{CT}$ by the maximum
principle on the disk. Cauchy estimates on smaller disks give bounds
$e^{CT}$ for their first derivatives and for the first three derivatives
of $p(s+\xi)$, using the branch of $\log\lambda_s$ near one.

In particular the Hessian satisfies
\begin{equation}\label{hess}
 e^{-CT}\mathrm{Id}\ \le\ \nabla^2 p(s)\ \le\ e^{CT}\mathrm{Id}.
\end{equation}
For the lower bound use \eqref{twist} on $\lambda_s(\ii y)^N$ and
compare the quadratic terms of its log modulus along every real line
through zero. The upper bound follows from the derivative estimates.
Hessian statements are vacuous when $d=0$.

\subsection{The perturbed pressure}

Write $\Ma_j=m_jD_j$. By \eqref{penalty} and $|a_j|=O(L_j)$,
in the above domain $|z|\le1+2\eta$, $|\xi|\le r_0$,
\begin{equation}\label{markerest}
 |m_j|=\left|(ze^{-p(s)})^{L_j}e^{(s+\xi)\cdot a_j}\right|
 \le e^{-\kappa L_j T/2}
\end{equation}
after increasing $C_1,C_2$. For $|\xi|\le r_0$, the resolvent bound
and \eqref{markerest} give an inverse of $1+\Sa$ of norm at most two
outside the inner disks for large $m$. Near $1$ this
also holds on $\ker E_0$ by the preceding holomorphic bound. On
$\operatorname{ran}E_0$ the action of $\Ua_i$ is
\begin{equation}\label{perturbed}
 \frac{N_i(z,\xi)}{H(z,\xi)},\qquad
 H=1-z\lambda_s(\xi)+m_1N_1+m_2N_2 .
\end{equation}
This cancellation is the point at which a common moving pole is needed.

On $|z-1|=\eta/3$ the unperturbed term has modulus at least a constant
times $\eta$ after shrinking $r_0$ so that $|1/\lambda_s(\xi)-1|<\eta/6$.
The perturbation is bounded by $2e^{CT-\kappa mT/2}$.
Thus $H$ has a single simple zero $\zeta_s(\xi)$ in that disk. Its
equation yields, with a fixed $b>0$,
\[
 |\zeta_s(\xi)-1/\lambda_s(\xi)|\le e^{-bmT}.
\]
The zero depends holomorphically on $\xi$ and is positive for real $\xi$.
Define locally
\begin{equation}\label{star}
 p_*(s+\xi)=p(s)-\log\zeta_s(\xi),\qquad
 R_i(\xi)=-\frac{N_i(\zeta_s(\xi),\xi)}
                  {\zeta_s(\xi)H_z(\zeta_s(\xi),\xi)} .
\end{equation}
After another decrease of the $\xi$-radius to $e^{-CT}$ we have, for
a fixed $b'>0$ and all large $m$,
\begin{align}
 |D^j(p_*-p)(s+\xi)|&\le e^{-b'mT}\qquad (0\le j\le3),\label{close}\\
 |R_i(\xi)|+\|D R_i(\xi)\|&\le e^{CT},\qquad R_i(0)\ge e^{-CT},
 \label{amplitude}\\
 e^{-CT}\mathrm{Id}&\le\nabla^2p_*(s)\le e^{CT}\mathrm{Id}.
 \label{starhess}
\end{align}
Indeed, Cauchy estimates for the zero displacement and logarithm cost
only $e^{CT}$ for the indicated orders. A Cauchy estimate in $z$ gives
$H_z=-\lambda_s(\xi)+O(e^{-b'mT})$ at the zero after decreasing $b'$.
At zero twist the amplitude differs from $h\pi_{i,s}(b_i)$ by at most
$e^{-b'mT}$, using \eqref{num} and the derivative bound for $N_i$.
Finally apply \eqref{hess}. In particular all third derivatives of $p_*$
are bounded by $e^{CT}$ on the reduced domain.

For $\omega^a=1$ put $D_\omega=\diag(\omega^{j_u})_{u\in D}$. Since
a length from $u$ to $v$ is $j_v-j_u$ modulo $a$,
\begin{equation}\label{rotation}
 \Ua_i(\omega z,\xi)=D_\omega^{-1}\Ua_i(z,\xi)D_\omega.
\end{equation}
This holds first as germs at zero and then meromorphically, and likewise
for $\Ga_i,\Ma_i$. We have therefore located all poles inside
$|z|\le1+2\eta$. Shrink the $\xi$-radius if necessary so the amplitudes
stay nonzero by \eqref{amplitude}. For real $\xi$, in the original
variable $e^{-p(s)}\zeta_s(\xi)$ is the smallest positive pole. This
identifies the branches on overlaps of real neighborhoods, justifying
$p_*$ as a single real function on $\R^d$. The argument uses only
meromorphic continuation of the series from zero.

Return to $w=k/n=\nabla p(\theta)$. For all large $m$ choose $s$ with
\begin{equation}\label{saddle}
 |s-\theta|\le1,\qquad \nabla p_*(s)=w.
\end{equation}
Indeed on the unit sphere about $\theta$ the increase of
$p(t)-w\cdot t$ over its value at $\theta$ is at least
$\tfrac12 e^{-C(2+|\theta|)}$ by integrating \eqref{hess}.
On the whole ball \eqref{close} bounds the perturbation by
$e^{-b'm(1+|\theta|)/2}$. A minimum of $p_*(t)-w\cdot t$ on that
ball is interior. In dimension zero take $s=0$.

\subsection{Extracting a coefficient}

Use this $s$ as center. For $|y|\le h_0=e^{-C_3T}$ sufficiently small,
move the $z$ contour out to $|z|=1+\eta$. At $\zeta_s(\ii y)$ the
amplitude in entry $(u,v)$ is $R_i(\ii y)/h$. By \eqref{rotation}
the contribution from $\omega\zeta_s(\ii y)$ is multiplied by
$\omega^{j_v-j_u-n}=1$ on the required support. The uniform contour
bounds above thus give
\begin{equation}\label{firstcoeff}
 [z^n](\Ua_i)_{uv}(z,\ii y)=
 \frac{a}{h}R_i(\ii y)\zeta_s(\ii y)^{-n}
 +O\big(e^{CT}(1+\eta)^{-n}\big).
\end{equation}
The sign of the amplitude in \eqref{star} comes from subtracting the
residue on moving the contour out. By \eqref{starhess} and the third
derivative bound, increasing $C_3$ if necessary gives
\begin{equation}\label{decay}
 \Re(p_*(s+\ii y)-p_*(s))\le -e^{-CT}|y|^2\qquad(|y|\le h_0).
\end{equation}

For $y\in[-\pi,\pi]^d$ with $|y|\ge h_0$, \eqref{twist} gives a
holomorphic resolvent of norm at most $e^{CT}$ on
$|z|\le1+e^{-C_4T}$ for $C_4$ sufficiently large. Indeed group the powers
in blocks of length $N$, choosing the radius increment so that the block
norm is at most $1-e^{-CT}$. The marker estimate \eqref{markerest}
holds for every purely imaginary $\xi$, since the twist has modulus
one. Thus the norm of $\Sa$
is less than $1/2$ there, so the coefficient is bounded as in the error
of \eqref{firstcoeff} with $\eta$ replaced by $e^{-C_4T}$.

For fixed $u,v,n$ the label frequencies after multiplication by
$e^{-\ii y\cdot k}$ are integral by \eqref{coset}, including in the
mixed products defining $\Ua_i$. Restore the original variable and
apply Fourier inversion. Dividing $[z^n x^k](U_i)_{uv}$ by
$\exp(np_*(s)-s\cdot k)$ gives
\begin{equation}\label{integral}
 \frac{a}{h(2\pi)^d}\int_{|y|\le h_0}
 R_i(\ii y)\exp\big(n[p_*(s+\ii y)-p_*(s)-\ii w\cdot y]\big)\,dy
 +O\big(e^{CT}e^{-n e^{-CT}}\big).
\end{equation}
The contour errors acquire a factor $\exp(n(p(s)-p_*(s)))$, which
is absorbed by \eqref{close} for large $m$ since the displacement is
smaller than half the logarithm of either contour radius.
When $d=0$ the main term is $aR_i(0)/h>0$.

Now choose $\delta>0$ so small that if $|\theta|\le\delta\log n$,
every fixed factor $e^{CT}$ in \eqref{close}--\eqref{integral}, in the
third derivative estimates and in $1/h_0$, is at most $n^{1/40}$ for
all sufficiently large $n$. This is possible by $T\le2+|\theta|$.
On $|y|\le n^{-2/5}$ the exponent is
\[
 -\tfrac n2 y^\top J y+O(ne^{CT}|y|^3),\qquad J=\nabla^2p_*(s),
\]
by \eqref{saddle}. The error is $o(1)$ uniformly and
$R_i(\ii y)/R_i(0)=1+o(1)$ uniformly there. The real part of the
integrand is thus bounded below by
$\tfrac12 R_i(0)\exp(-ny^\top J y/2)$ on that ball. Its integral
is bounded below by an inverse polynomial, as seen on
$|y|\le n^{-1/2-1/40}$. The rest of the integral is smaller in absolute
value than every inverse polynomial by \eqref{decay}, and so is the
error term. This proves positivity for the remaining tilts.
With this $\delta$ fixed, take $m$ above all the thresholds, including
that of \eqref{seriesbound}. This proves Lemma~\ref{pos} and completes
the proofs of Theorems~\ref{mainA} and \ref{mainB}.

\section{One code on a parameter domain}\label{analytic}

Theorem~\ref{mainB} uses joint data. Separate tests can lose information
even on two letters. At two parameter values take the Bernoulli
probabilities $(1/3,1/4)$ for the first source and $(1/3,3/4)$ for
the second. At each index a letter permutation works. At joint tilt
$(1,1)$ the exponentiated pressures are $7/12$ and $5/12$,
so there is no common magic word isomorphism.

For analytic families one can pass from individual isomorphisms
on a sufficiently large set of parameters to a common isomorphism.
The question concerns simultaneous invertibility with specified
source and target laws. For comparison, Harvey, Holroyd, Peres and
Romik \cite{HHPR} construct finitary factors with exponential tails
under a strict entropy gap and obtain source universality for
Bernoulli inputs.

\begin{theorem}\label{analyticthm}
On two fixed irreducible graphs let the allowed transition probabilities
be positive real-analytic functions on a connected open set
$U\subset\R^m$. Allow fixed actions as in \eqref{skew} preserving the
respective laws throughout $U$. Suppose that on a set of positive
Lebesgue measure in $U$ there are equivariant isomorphisms with finite
expected coding radii in both directions. The maps may depend on the
parameter. Then one equivariant magic word homeomorphism works on all
of $U$, with uniform exponential tails on compact subsets.
A nonmeagre parameter set also suffices, as does any uncountable set
when $m=1$.
\end{theorem}
\begin{proof}
Use the fixed presentations of Section~\ref{data}. Their transition
probabilities are ratios of finite sums of original cylinder probabilities
with positive denominators. These are analytic by simplicity of the
stationary eigenvalue. For each pair of paths of equal length, one on
each side, take the difference of their transition products.
Outside a countable union of proper analytic zero sets, every product
equality that holds at the parameter holds identically. These exceptional
sets are nowhere dense and null (by local power series and Fubini, or
by stratifying according to the order of the first nonzero derivative
and using the implicit function theorem). In one variable each proper
zero set is discrete.

Choose a parameter from the hypothesis outside the union and apply
the single-law construction. Its stopped paths have equal lengths and
equal products in the two graphs. The further higher block recoding
in Section~\ref{markers} only reads products on appended edges.
All equalities used in matching therefore hold identically. The same
parsing and path bijections give all the isomorphisms by
Section~\ref{parse}, and compactness gives the uniform bounds.
In the deterministic case the same phase match works throughout.
\end{proof}

\section{Markov equivalence and ordered cohomology}\label{cohom}

Let $\M(X)$ denote the fully supported finite-memory Markov measures of
an irreducible shift of finite type $X$, and $\M_n(X)$ those of memory
at most $n$. In Tuncel's definition \cite[p.~305]{Tuncel87},
\emph{Markov equivalence} of $X$ and $Y$ is given by a sequence of
shift-commuting hyperbolic homeomorphisms $\phi_n:\Om_X\to\Om_Y$.
For every $\mu\in\M(X)$ the pushforwards $(\phi_n)_*\mu$ must eventually
equal one fixed $F\mu\in\M(Y)$, and the same requirement holds in the
other direction for the inverses. This defines a bijection $F$.
Tuncel proved that Markov equivalence preserves the zeta function,
obtaining a correspondence of periodic orbits that respects weights.

On these domains we can use magic words for the hyperbolicity requirement.
In detail, for a continuous shift map with memory $m(x)$ and anticipation
$b(x)$, the hyperbolicity condition in \cite[\S1]{Tuncel87} requires
\[
 \sup_{n\ge0}(m(\sigma^n x)-n),\qquad
 \sup_{n\ge0}(b(\sigma^{-n} x)-n)
\]
to be finite at every doubly transitive point, in both directions of
the homeomorphism. By the marker proposition in \cite[\S2]{Tuncel87}
there is a cylinder on which the right half of the output is determined
by the right half of the input with a fixed left collar, and likewise
for the left half. One obtains this cylinder by Baire category on
$\Om_X$ using continuous integer-valued determining windows and taking
a common bound on the two suprema. Enlarge the cylinder to include the
collars and the memory of the shift of finite type. Between two copies,
one can change either outside tail while holding the other fixed. The
two half-line assertions then give the magic word property by splicing.
Conversely, take as windows the intervals out to copies lying strictly
on either side of the site. A fixed previous copy bounds how far back
windows for all future sites need go, and likewise in reverse.

For $X$ write
\[
 \begin{aligned}
 H(X)&=C(X,\Z)/\{u\circ\sigma-u:u\in C(X,\Z)\},\\
 H^+(X)&=\{[f]: f\ge0\},\qquad e_X=[1].
 \end{aligned}
\]
The positive cone thus consists of classes admitting a nonnegative
representative. Write $H_\R(X)$ for locally constant real functions
modulo locally constant real coboundaries. For $\mu\in\M(X)$ let
$f_\mu$ be the log transition probability on a sufficiently high block
presentation, pulled back to $X$. Passing to longer blocks only shifts
the potential when reading the appended edge, so its class is well-defined.

\begin{main}\label{mainC}
Irreducible shifts of finite type $X,Y$ are Markov equivalent if and
only if
\[
 (H(X),H^+(X),e_X)\simeq(H(Y),H^+(Y),e_Y).
\]
More precisely the eventual pushforwards $F$ correspond bijectively to
these unital order isomorphisms $\Psi$ by
\begin{equation}\label{psi}
 [f_{F\mu}]=\Psi_\R[f_\mu].
\end{equation}
One can choose $\phi_n$ implementing $F$ on all of $\M_n(X)$ and
$\phi_n^{-1}$ implementing $F^{-1}$ on all of $\M_n(Y)$, with magic
words in both directions.
\end{main}

\subsection{Potentials and the integral subgroup}

After shifting potentials, which preserves their classes, pass to a high
enough block graph to represent any finite list by edge functions.
All closed sums of a potential vanish precisely when it is a coboundary,
by integrating from a root. All closed sums are integral precisely
when the class has an integer representative. For the latter assertion,
integrate modulo $\Z$, lift the resulting vertex values to $\R$ and
subtract their increments. Likewise, nonnegativity of all closed sums
gives a nonnegative representative by subtracting increments of shortest
path distances from the root. These distances are integral when the
weights are integral. This identifies $H(X)$ inside $H_\R(X)$.
Moreover $H_\R(X)=H(X)\otimes_\Z\R$, by the edge and vertex
description on finite graphs followed by passage to the direct limit
(or by tensoring the coboundary presentation on locally constant functions).

Let $P_X(f)$ be the log Perron root for edge entries $e^{f(e)}$.
It is independent of higher blocks and of adding coboundaries by
lifting the right vector and diagonal similarity. Perron normalization
gives a fully supported Markov law $\mu$ with
\[
 [f_\mu]=[f]-P_X(f)e_X.
\]
The normalization is unchanged by constants and vertex coboundaries
and recovers a stochastic matrix from its log entries. Hence the
zero-pressure classes correspond bijectively to $\M(X)$, and together
with $e_X$ span $H_\R(X)$. Finally all closed sums of $f$ are nonnegative
if and only if
\begin{equation}\label{positivecone}
 \lim_{s\to+\infty}P_X(-sf)/s\le0 ,
\end{equation}
since the limit is minus the smallest cycle mean by the proof of
\eqref{support}.

\subsection{Necessity in Theorem~\ref{mainC}}

For any finite list $\mu_1,\ldots,\mu_k$ choose one term of a Markov
equivalence realizing all their images. Theorem~\ref{mainB} with
trivial group gives equality on the two sides of the groups generated
by the vectors
\[
 \left(|D|,\ \sum_D f_{\mu_1},\ldots,\sum_D f_{\mu_k}\right)
\]
over closed paths $D$, and equality of pressures for every real
linear combination of the listed potentials and their partners.
Constants can be included since they shift both pressures equally.

A linear relation on $e_X,[f_{\mu_1}],\ldots,[f_{\mu_k}]$ means
precisely that the corresponding functional vanishes on this group.
Thus \eqref{psi} and preservation of the unit define a linear bijection
of the real spaces. A linear combination represents an integral class
exactly when its functional takes integer values on the group.
This identifies the integral subgroups, and \eqref{positivecone}
identifies their positive cones. Spanning gives uniqueness.

\subsection{Realizing a given order isomorphism}

A unital order isomorphism induces a bijection of periodic orbits
preserving least periods and all corresponding orbit sums. We recall
the argument of \cite[\S1]{BH}. Positive homomorphisms $H(X)\to\R$
taking the unit to one correspond to invariant probabilities by
evaluation on clopen sets. Indeed finite additivity suffices on this
algebra by compactness, and vanishing on coboundaries gives invariance.
Extreme homomorphisms correspond to ergodic probabilities. Discrete
range forces finite support, since every clopen meeting the support has
mass bounded below. The uniform probability on a least-period $r$ orbit
gives an extreme homomorphism of range $r^{-1}\Z$, since clopens can
separate the points of the orbit. Thus the range records $r$, and
multiplying the evaluations by $r$ recovers the orbit sums, also after
real extension.

It follows that $\Psi_\R$ preserves pressure. For corresponding
potentials and every $n$ the sums
\[
 \sum_{x\in\Fix(\sigma^n)}\exp\left(\sum_{i=0}^{n-1} f(\sigma^ix)\right)
\]
coincide. These are traces of powers of the weighted adjacency matrices,
whose $n$-th roots have limsup equal to the Perron root by taking
multiples of the period. Hence \eqref{psi} defines a bijection $F$.
For each $n$ pair every law in
\[
 \M_n(X)\ \cup\ F^{-1}(\M_n(Y))
\]
with its image. On each side these classes lie in a finite-dimensional
span, by the finite number of allowed blocks of any fixed length and
linearity of $\Psi_\R$ and its inverse. Represent a basis on a common
higher block graph. Perron normalization there realizes the whole family
with bounded memory. Matching periodic orbits identifies the joint
closed-path groups, including all coordinates at once, and the pressure
identity holds for every joint tilt. Theorem~\ref{mainB} supplies the
required $\phi_n$. This proves Theorem~\ref{mainC}.

\begin{example}
Forgetting the unit, \cite[Theorem~1.12]{BH} shows that Markov
equivalence implies flow equivalence. Thus equality of ordinary zeta
functions leaves a further obstruction. For instance the mixing edge
shifts of
\[
 A=\begin{pmatrix}3&2\\2&5\end{pmatrix},
 \qquad B=\begin{pmatrix}3&1\\4&5\end{pmatrix}
\]
have the same zeta function, since the determinants $\det(1-zA)$ and
$\det(1-zB)$ equal $1-8z+11z^2$. The Smith factors of $1-A$ and $1-B$
give Bowen--Franks groups $(\Z/2\Z)^2$ and $\Z/4\Z$, respectively.
These distinguish the flow classes \cite[\S2]{BH}, so the shifts are
not Markov equivalent. Their individual maximal-entropy measures admit
a magic word isomorphism by Theorem~\ref{mainA}, since a closed walk
of length $r$ has weight $\rho(A)^{-r}$ on either side and the pressures
are $(1-t)\log\rho(A)$.
\end{example}

\section{Other coding conditions and observed processes}\label{hidden}

The classification also applies when we know only that two processes
can be connected by a sequence of finite-mean changes of coordinates.
We give the transfer argument because an elementary estimate for one
radius inside another random window can involve higher moments.

\begin{proposition}\label{transfer}
In the single-law statement of Theorem~\ref{mainB} either of the
following can replace the existence of a finite-mean isomorphism.
\begin{enumerate}
\item There is an isomorphism satisfying \eqref{cut} in both directions.
\item There is a finitary isomorphism preserving both asymptotic
relations in both directions on conull sets. The two relations mean
eventual agreement towards $+\infty$ and towards $-\infty$, respectively.
\end{enumerate}
In both cases one retains the required equivariance.
\end{proposition}
\begin{proof}
The first assertion follows from Section~\ref{insertion}. For the second,
\cite[Corollary~5.2]{Sch87} gives equality of $\beta$ for finitary
hyperbolic structure preserving isomorphisms of irreducible Markov shifts.
For the remaining invariants, the two asymptotic relations give the
agreements used in \eqref{insert} for each individual insertion, by
comparing $Jx$ to $x$ on the left and $\sigma^n Jx$ to $gx$ on the
right. Thus $L$ and the tables agree. Conversely magic words give
both properties on the doubly transitive sets.
\end{proof}

Condition \eqref{cut} is stable under composition. For two maps with
this property restrict to common conull domains. If $m$ works at $x$
for the first map $\Phi$, apply the second property at
$\sigma^{\pm m}\Phi x$. The sum of $m$ and the larger of the two
new bounds works for the composition. Thus a finite chain of
finite-mean isomorphisms through arbitrary stationary processes between
two irreducible finite-state Markov processes can be replaced by one
magic word isomorphism.

\subsection{Finitarily recoverable hidden states}

Let $X$ be a fully supported irreducible finite-state Markov chain and
let $Y=\pi X$ be a finite-window observation with its induced law.
Use higher blocks to make $\pi$ a letter map on a one-step presentation.

\begin{lemma}\label{observed}
The following are equivalent.
\begin{enumerate}
\item The hidden path is almost surely recoverable by a finitary inverse.
\item Some observed word forces one hidden state at a specified site
in the word, and any two hidden paths with the same endpoints and the
same observation coincide.
\item Some doubly transitive observed point has a singleton fiber.
\end{enumerate}
In these cases the observation restricts to a magic word isomorphism
of the doubly transitive sets.
\end{lemma}
\begin{proof}
For (1) take a determining window for recovery at zero. Full support
makes the state forced on all lifts. Two distinct paths with the same
endpoints and observation would give a nonsingular substitution on a
positive cylinder preserving the observation, contradicting recovery.

Under (3), compactness gives a determining window for the hidden state
at zero of the unique lift. Surround any hidden block by lifts of the
determining word using irreducibility. The resulting observation occurs
arbitrarily far in both directions in the given point. The path between
the forced states at any such occurrence must be the prescribed one,
since replacement would otherwise give another lift. Thus the unique
lift is doubly transitive. Two distinct paths as in (2) would again
contradict uniqueness by replacement.

Under (2), two copies of the word determine the entire hidden path
between their forced states. This gives a unique lift for every doubly
transitive observation, itself doubly transitive by the same surrounding
argument. Every doubly transitive hidden point projects to a doubly
transitive observation. This gives (3), and the magic word inverse gives
(1) since the full-support ergodic laws give these sets full measure.
\end{proof}

\begin{corollary}\label{sofic}
For two observations satisfying Lemma~\ref{observed}, finite-mean
finitary isomorphism in both directions is classified by $\beta$ and
$L$ of their hidden chains. The same criterion applies to the conditions
in Proposition~\ref{transfer}, and the resulting isomorphism can be
chosen with magic words and exponential tails on the observed processes.
If given actions lift continuously to the presentations intertwining
the observations, the equivariant version uses the full data of
Theorem~\ref{mainB}.
\end{corollary}
\begin{proof}
Lift an isomorphism using the observation on the source and inverse
observation on the target. Condition \eqref{cut} passes through both
maps, as does finitary preservation of the two asymptotic relations.
The lifts of the actions preserve the hidden laws by uniqueness almost
surely. Apply Proposition~\ref{transfer} for necessity.
For sufficiency descend the magic word isomorphism of the hidden chains.
Magic words compose here. Take an input cylinder forcing a copy of the
second map's word by surjectivity and relative continuity. Extend it on
both sides to include copies of the first map's word outside that
cylinder. Between two copies of this longer word the first rule
determines the intermediate segment including both forced second words.
The second rule therefore gives the desired determination.
The waiting time for the longer observed word has an exponential tail
by waiting for any one hidden lift. Applying necessity to the identity
also gives independence of presentation within this class.
\end{proof}

For example take edges $E\xrightarrow{1}E$, $E\xrightarrow{0}O$,
$O\xrightarrow{0}E$ with probabilities $p,1-p,1$, $0<p<1$.
The observations are the labels of the edges. A $1$ forces the hidden
edge and thereafter the labels determine the path. Runs of zeros of
arbitrary length following a $1$ make the next-symbol law depend on
parity, precluding any fixed Markov order. In this example
\[
 \beta_p(t)=\frac{p^t+\sqrt{p^{2t}+4(1-p)^t}}2,\qquad
 L_p=\langle(1,\log p),(2,\log(1-p))\rangle .
\]
The vertex and edge weighted matrices have the same nonzero spectrum
by factoring through the terminal vertex. The two first returns to
$E$ generate the loops up to cyclic rotation.

\subsection{Stationary chains with several components}

For any stationary finite-state chain, discard states of zero mass.
The graph is then a disjoint union of closed irreducible classes.
The complete invariant for finite-mean isomorphism is the multiset of
class masses with the respective data of Theorem~\ref{mainA}.
Indeed an isomorphism permutes the ergodic components preserving
mass, and the current letter identifies the component. The codes
have magic words on each component and a global exponential bound.
For a commuting finite group action, match the components by an
equivariant mass-preserving bijection. In each orbit compare the
data in Theorem~\ref{mainB} for the stabilizer of one representative.
Transport the code by the group to the remaining components.
Stabilizer equivariance makes the choice of transport immaterial, and
all the group maps have bounded windows.

\end{document}